\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={One bit through a macroscopic interval of shells},pdfauthor={Yan Ru Pei},pdfkeywords={point-to-set correlations, Edwards-Anderson model, site overlap, Markov chains, random-cluster model}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{\bfseries One bit through a macroscopic interval of shells}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[3pt]\small\href{https://doi.org/10.5281/zenodo.25480569}{https://doi.org/10.5281/zenodo.25480569}}
\begin{document}
\maketitle

\begin{abstract}
Consider a zero-field nearest-neighbor Ising model on growing free or periodic cubes in fixed dimension. Suppose the mean squared site overlap of two independent spin samples at the same couplings stays bounded away from zero. We show that one sample then carries a sign that can be read separately on each of a linear number of consecutive shells. The readings agree simultaneously with arbitrarily high prescribed probability, and their squared correlations with the spins on their respective shells have a spatial average bounded away from zero. The interval length can depend on the prescribed error. Conversely, a uniform lower bound on this spatial average greater than four times the error implies a positive lower bound on the mean squared overlap. If the overlap bound holds in disorder average, a center, radii and threshold chosen before seeing the couplings work with uniformly positive disorder probability. The proof thresholds a reverse martingale on an interval where it loses little variance. We also give an exact variational formula for the second moment of a bounded centered additive observable of a finite Markov chain using couplings of one fair bit to adjacent states. For three- and four-state ferromagnetic Potts models the two tests apply to averaged squared random-cluster connectivity.
\end{abstract}

\section{Reading a sign on many shells}

In a zero-field Ising model let $\sigma,\tau$ be independent samples at the same couplings. The second moment of their site overlap is
\begin{equation}\label{eq:replica}
 E\left(\frac{1}{N}\sum_x \sigma_x\tau_x\right)^2
 =\frac{1}{N^2}\sum_{x,y}(E\sigma_x\sigma_y)^2,
\end{equation}
where $N$ counts the sites and $E$ denotes thermal expectation. A lower bound on this average says that many pairs of spins are correlated in absolute value. Can a single sign be read from each of many successive layers of \emph{one} spin sample? We ask that the readings agree simultaneously and that they detect some of the actual spins. The latter requirement rules out the constant sign, which always passes the agreement test.

\subsection{A finite graph criterion}

Let $G=(V,\mathcal E)$ be a finite connected graph with $N=|V|$. Each site has a spin taking values in a finite set. Write $P$ for their joint law. For a center $x$ let $S_i$ consist of the vertices at graph distance $i$ from $x$, and write $X_i$ for the entire spin configuration on $S_i$. Use all nonempty shells $S_0,\ldots,S_s$, beginning with $S_0=\{x\}$. Assume for each center that $X_0,\ldots,X_s$ form a Markov chain. In a nearest-neighbor Gibbs law this follows by conditioning on $X_i$. No edge joins the strict interior to the strict exterior, so their conditional law factors. All conditional expectations below need only be defined on the support.

Choose real functions $f_y$ of the individual spins with $E f_y=0$ and $|f_y|\le 1$. Set
\begin{equation}\label{eq:F}
 C_{xy}=E[f_xf_y],\qquad F=\frac{1}{N^2}\sum_{x,y\in V} C_{xy}^2.
\end{equation}
Given an interval $[p,q]\subseteq[0,s]$ of integer radii, let $U=\bigcup_{i=p}^q S_i$ and let $i(y)$ be the radius of site $y$. For deterministic signs $b_i=b_i(X_i)$ define the mass $\rho$ and visibility $v$ by
\begin{equation}\label{eq:visibility}
 \rho=\frac{|U|}{N},\qquad
 v=\frac{1}{|U|}\sum_{y\in U}\big(E[b_{i(y)} f_y]\big)^2 .
\end{equation}
Thus every site has equal weight within $U$. The signs may be biased. We measure information in bits and write $u_+=\max\{u,0\}$.

\begin{theorem}[Simultaneous agreement and visibility]\label{thm:shell}
If $F\ge\delta>0$, then for every $0<\epsilon\le 1$ there are a center $x$, an interval $[p,q]$ and a threshold $t\in[-1,1]$ such that
\[
 b_i=\sgn(h_i-t),\qquad h_i=E[f_x\mid X_i],\qquad p\le i\le q,
\]
satisfy
\begin{equation}\label{eq:exist}
 P(b_p=\cdots=b_q)\ge 1-\epsilon,\qquad
 \rho\ge \frac{\delta^2\epsilon^2}{128},\qquad
 v\ge \frac{\delta}{8}.
\end{equation}
Take $\sgn(0)=1$. Conversely, for any shell signs with agreement probability at least $1-\epsilon$, put $r=(\sqrt v-2\sqrt\epsilon)_+$. Then
\begin{equation}\label{eq:converse}
 F\ge \rho^2 r^4,\qquad
 I(X_p;X_q)\ge \frac{(r^2-4\epsilon)_+^2}{2\ln 2}.
\end{equation}
The converse needs no Markov assumption.
\end{theorem}

For $\epsilon\le\delta/256$, the visibility in \eqref{eq:exist} gives
$r^2-4\epsilon\ge \delta(1-1/\sqrt 2)/8>0$.
On a general graph even one shell can carry a positive fraction of the volume. On a free or periodic cube of side $L$ in fixed dimension $d$, each graph-distance shell has at most $2L^{d-1}$ sites. Once the first $d-1$ coordinates are given, the required distance in the last coordinate leaves at most two choices. Hence $q-p+1\ge \rho L/2$.

\subsection{The choice of observable}

By separation, conditioning on all spins at distance at least $i$ gives the same $h_i$ as conditioning on $X_i$. Thus $E h_i^2$ is the quadratic point-to-set correlation for the chosen probe, before taking the supremum over probes in Montanari and Semerjian \cite[\S3, Eq.~(14)]{MS}. Indeed $E[f_xh_i]=E h_i^2$ and $E h_i=0$. For $i\ge1$ the exterior here starts just beyond radius $i-1$.

The choice of what to reveal matters for Ising systems. In \cite[\S1]{bond} the interior probe is a bond product, and in \cite[Theorem~1]{boundaries} the observations retain only relative spin patterns on each boundary. Here the observer sees the full spin configuration on one shell. A sign that is a function only of its relative pattern has zero correlation with every single spin under global spin-flip symmetry. This follows by reversing the whole sample. In particular, the endpoint information in \eqref{eq:converse} concerns the full observations.

We use the decrease of $E h_i^2$ to choose a long interval. A common random threshold then controls the probability of \emph{any} disagreement there. To preserve visibility, we test the thresholded predictions against the whole row $(C_{xy})_{y\in U}$. This second step permits a deterministic threshold even when the correlations have different signs. Section~\ref{sec:fixed} uses the proportion of successful thresholds to choose the geometry before observing random couplings. Section~\ref{sec:variational} gives a different test of $F$ using only adjacent pairs of shells of two replicas.

\section{One threshold for an interval}

Fix a center and write $\mathcal G_i=\sigma(X_i,\ldots,X_s)$ for the exterior information. The Markov property gives $h_i=E[f_x\mid\mathcal G_i]$, so $h_i$ is a reverse martingale. Its second moments $u_i=E h_i^2$ are nonincreasing, with
\begin{equation}\label{eq:drop}
 E(h_p-h_q)^2=u_p-u_q\qquad (p\le q).
\end{equation}
For an interval $[p,q]$ define
\[
 w=\frac{1}{|U|}\sum_{y\in U} C_{xy}^2,\qquad
 b_i(t)=\sgn(h_i-t).
\]
Write $\lambda$ for the uniform probability measure on $[-1,1]$.

\begin{lemma}[Choice of threshold]\label{lem:threshold}
Suppose $w>0$ and $u_p-u_q\le\eta$. For any $\epsilon>0$ the $\lambda$-measure of thresholds giving both agreement with probability at least $1-\epsilon$ and visibility at least $w/4$ is at least
\begin{equation}\label{eq:threshold}
 \frac{\sqrt w}{2-\sqrt w}-\frac{2\sqrt\eta}{\epsilon}.
\end{equation}
\end{lemma}

\begin{proof}
Read the interval from $q$ down to $p$. The process $h_i-h_q$ is then a martingale. For $M=\max_{p\le i\le q}|h_i-h_q|$, Doob's $L^2$ inequality gives
\[
 E M^2\le4E(h_p-h_q)^2\le4\eta.
\]
For completeness, at the first crossing of a level $a>0$ by the absolute value, the conditional expectation of $|h_p-h_q|$ is at least $a$. Summing over the possible crossing times gives $aP(M\ge a)\le E[|h_p-h_q|\ind_{\{M\ge a\}}]$. Integrating in $a$ yields $E M^2\le2E[M|h_p-h_q|]$, which implies the claimed inequality by Cauchy--Schwarz.

For a given spin sample, the thresholds causing some disagreement form an interval of length $\max_i h_i-\min_i h_i$, up to its endpoints. The average failure probability over $t$ is therefore at most $E M\le 2\sqrt\eta$. The thresholds with failure probability above $\epsilon$ have measure at most $2\sqrt\eta/\epsilon$.

To test the same thresholds for visibility, let
\[
 L(t)=\frac{1}{|U|}\sum_{y\in U} C_{xy}\, E[b_{i(y)}(t) f_y].
\]
Since $\int\sgn(z-t)\,d\lambda(t)=z$ for $|z|\le1$, and $f_y$ is measurable on its shell,
\[
 \int E[b_{i(y)}(t)f_y]\,d\lambda(t)
 = E[h_{i(y)}f_y]=C_{xy}.
\]
Consequently $\int L\,d\lambda=w$. Cauchy--Schwarz gives $|L(t)|\le\sqrt{w v(t)}\le\sqrt w$, where $v(t)$ denotes the visibility at $t$. If $\alpha=\lambda\{t:L(t)\ge w/2\}$, then
\[
 w\le\alpha\sqrt w+(1-\alpha)w/2,\qquad
 \alpha\ge\frac{\sqrt w}{2-\sqrt w}.
\]
Every threshold counted by $\alpha$ has $v(t)\ge w/4$. Removing the failures gives \eqref{eq:threshold}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shell}]
Choose $x$ with $N^{-1}\sum_y C_{xy}^2\ge\delta$. Put $\eta=\delta\epsilon^2/32$ and group the radii by the integer part of $u_i/\eta$. Monotonicity makes every nonempty group an interval, and there are at most $1+1/\eta\le 2/\eta$ groups. Each satisfies the drop bound in Lemma~\ref{lem:threshold}.

The weighted mean of their $w$'s with weights $\rho$ is at least $\delta$. Groups with $w<\delta/2$ contribute at most $\delta/2$. Because $w\le1$, the remaining groups have combined mass at least $\delta/2$. One of them has
\[
 \rho\ge \frac{\delta\eta}{4}=\frac{\delta^2\epsilon^2}{128},
 \qquad w\ge\delta/2 .
\]
Here $2\sqrt\eta/\epsilon\le \sqrt w/2<\sqrt w/(2-\sqrt w)$. Lemma~\ref{lem:threshold} gives the required threshold and $v\ge\delta/8$.

For the converse use $b_p$ on every shell. Since $P(b_i\ne b_p)\le\epsilon$, we have $\|b_i-b_p\|_2\le2\sqrt\epsilon$. Hence for $a_y=E[b_p f_y]$,
\begin{equation}\label{eq:projection}
 \left(\frac{1}{|U|}\sum_{y\in U}a_y^2\right)^{1/2}
 \ge(\sqrt v-2\sqrt\epsilon)_+=r .
\end{equation}
The matrix $C_U=(C_{yz})_{y,z\in U}$ dominates $aa^\top$ in positive semidefinite order. Indeed for any vector $z$,
\[
 (z^\top a)^2
 =\left(E\left[b_p\sum_{y\in U} z_y f_y\right]\right)^2
 \le E\left(\sum_{y\in U}z_y f_y\right)^2
 =z^\top C_U z .
\]
Its largest eigenvalue is thus at least $\sum_y a_y^2$. The squared Frobenius norm includes the square of this eigenvalue, giving
\[
 F\ge N^{-2}\sum_{y,z\in U} C_{yz}^2
 \ge N^{-2}\left(\sum_{y\in U} a_y^2\right)^2
 \ge \rho^2 r^4 .
\]

Since $E f_y=0$, Cauchy--Schwarz also gives $a_y^2\le\Var(b_p)$. By \eqref{eq:projection}, $\Var(b_p)\ge r^2$. Now
\[
 \Cov(b_p,b_q)
 =\Var(b_p)+E[(b_p-E b_p)(b_q-b_p)]
 \ge r^2-4\epsilon.
\]
Write $\nu$ for the law of $(X_p,X_q)$ and $\pi$ for the product of its marginals. The covariance is the difference of the expectations of the sign product under $\nu$ and $\pi$, so its absolute value is at most $2\|\nu-\pi\|_{\mathrm{TV}}$.

In bits, Pinsker's inequality reads
$I(X_p;X_q)\ge 2\|\nu-\pi\|_{\mathrm{TV}}^2/\ln 2$.
Indeed, group the atoms according to the event $\{\nu>\pi\}$ and its complement. By convexity of $u\ln u$, relative entropy in nats is bounded below by the binary relative entropy with parameters $a,b$ equal to the two probabilities of that event. For $0<b<1$ the latter function of $a$ has value and first derivative zero at $b$ and second derivative $1/[a(1-a)]\ge4$ in the interior. Thus it is at least $2(a-b)^2$, with endpoint cases by continuity or triviality. Here $a-b=\|\nu-\pi\|_{\mathrm{TV}}$. Combining the bounds proves \eqref{eq:converse}.
\end{proof}

\section{Geometry chosen before the disorder}\label{sec:fixed}

Consider the zero-field nearest-neighbor Ising model on $\Lambda_L=\{1,\ldots,L\}^d$ with free or periodic boundary conditions, $d\ge1$. Let $J$ be any random vector of finite real edge couplings, absorbing inverse temperature into $J$. At fixed $J$ use the law
\[
 P_J(\sigma)=Z_J^{-1}\exp\left(\sum_{\{y,z\}\in\mathcal E}J_{yz}\sigma_y\sigma_z\right),
 \qquad \sigma\in\{-1,1\}^{\Lambda_L}.
\]
This includes the Edwards--Anderson model. Use $E_J$ for thermal expectation and $\Prob,\E$ for the law and expectation of the disorder. Spin-flip symmetry gives $E_J\sigma_y=0$. Take $f_y=\sigma_y$ and denote \eqref{eq:F} by $F_J$. By \eqref{eq:replica}, this is the mean squared overlap at fixed disorder.

Here we use shells for the sup distance, taking the shorter distance around each coordinate circle in the periodic case. This change gives simple control of the volume of an interval. Adjacent sites still differ in radius by at most one, so Gibbs separation and Lemma~\ref{lem:threshold} apply.

\begin{theorem}[Fixed center, radii and threshold]\label{thm:fixed}
Suppose $\E F_J\ge\delta>0$, $0<\epsilon\le\delta/256$, and set
\begin{equation}\label{eq:m}
 \eta=\frac{\delta\epsilon^2}{256},\qquad
 \theta=\frac{\delta\eta}{8},\qquad
 m=\left\lfloor\frac{\theta L}{2d}\right\rfloor .
\end{equation}
Assume $m\ge1$. There exist a center $x$, a starting radius $p\ge m$ and a threshold $t\in[-1,1]$, all independent of the realization of $J$, with the following property. For $p\le i<p+m$ let
\begin{equation}\label{eq:decoders}
 b_i=\sgn\big(E_J[\sigma_x\mid X_i]-t\big).
\end{equation}
With disorder probability at least $3\delta^{3/2}/64$, both
\begin{equation}\label{eq:fixed}
 P_J(b_p=\cdots=b_{p+m-1})\ge1-\epsilon,\qquad
 v_J=\frac{1}{|U|}\sum_{y\in U}(E_J[b_{i(y)}\sigma_y])^2\ge\frac{\delta}{16}
\end{equation}
hold, where $U=\bigcup_{i=p}^{p+m-1} S_i$. Each sign requires only the spins on its shell and the couplings of edges with at least one endpoint strictly inside it. The choices of $x,p,t$ may depend on $L$ and the law of $J$.
\end{theorem}

\begin{proof}
Choose $x,y$ independently and uniformly in $\Lambda_L$, independently of $J$. For a given $x$, divide the radii $0,\ldots,s$ into consecutive blocks of $m$ radii starting at zero. For each fixed $J,x$, write
\[
 h_i=E_J[\sigma_x\mid X_i],\qquad u_i=E_J h_i^2.
\]
Discard the first block and any incomplete final block. Also discard every complete block $[p,q]$ on which $u_p-u_q>\eta$. There are at most $1/\eta$ of these last blocks, since $u_i$ decreases from at most one and remains nonnegative.

A shell contains at most $2dL^{d-1}$ sites. Choose a coordinate attaining the sup distance and one of the two directions in that coordinate. This bounds the number even if a face is truncated or the two directions coincide. Each block therefore has mass at most $\theta$. The fraction of sites discarded is at most
\[
 \theta(2+1/\eta)\le 3\delta/8 .
\]
On a block with union $U$, let $w=|U|^{-1}\sum_{z\in U}(E_J[\sigma_x\sigma_z])^2$. Given $J,x$ and the block containing $y$, the site $y$ is uniform in the union of that block. Its conditional mean squared correlation with $x$ is $w$. Let $A$ be the event that this block was retained and $w\ge\delta/4$. Averaging over $J,x,y$ gives
\[
 \delta\le \E F_J\le 3\delta/8+\delta/4+\Prob_{J,x,y}(A),
 \qquad \Prob_{J,x,y}(A)\ge 3\delta/8 .
\]

For each triple in $A$, take a uniform independent threshold. Since
$2\sqrt\eta/\epsilon=\sqrt\delta/8\le\sqrt w/4$, Lemma~\ref{lem:threshold} gives a fraction at least $\sqrt w/4\ge\sqrt\delta/8$ of thresholds with agreement as in \eqref{eq:fixed} and $v_J\ge w/4\ge\delta/16$. Hence the joint probability of $A$ and these two conclusions is at least $3\delta^{3/2}/64$. Averaging first over $J$ fixes $x,y,t$ with at least this probability over $J$ alone. The initial partition depends only on $x$ and the geometry, so $x,y$ fix the block and its first radius $p$ independently of $J$.

Finally, $i\ge m\ge1$ puts $x$ in the strict interior. In the Gibbs law conditioned on $X_i$, all factors without an interior endpoint cancel from the conditional distribution of the interior. This proves the assertion about the inputs to \eqref{eq:decoders}.
\end{proof}

\subsection{An equivalent criterion along a sequence of cubes}

At fixed dimension, $\liminf_{L\to\infty}\E F_J>0$ is equivalent to the following condition. There exist constants $\gamma,\alpha,v_*>0$ and $0<\epsilon<v_*/4$ such that at every sufficiently large $L$ one can choose $x,p,m,t$ before observing $J$, with $p\ge m\ge\gamma L$, so that the signs \eqref{eq:decoders} have simultaneous agreement probability at least $1-\epsilon$ and $v_J\ge v_*$ on a disorder event of probability at least $\alpha$.

For the forward implication use a fixed positive lower bound $\delta$ and Theorem~\ref{thm:fixed}, observing that $m/L\ge\theta/(4d)$ when $m\ge1$. For the reverse implication, $|U|\ge m^d$. Indeed some coordinate attains distance $p+m-1$. In this coordinate choose one point at each of the $m$ distances from $p$ to $p+m-1$. In each other coordinate one can choose $m$ points of distance at most $m-1$, since the maximum distance from any coordinate of $x$ is at least $\lfloor L/2\rfloor$ and $2m-1\le p+m-1\le L-1$. Every such tuple lies in $U$. By \eqref{eq:converse},
\[
 \E F_J\ge\alpha\gamma^{2d}(\sqrt{v_*}-2\sqrt\epsilon)^4>0 .
\]
This criterion is separate at each size. It requires no alignment between the signs at different sizes and gives no estimate that would establish low-temperature order.

\section{A variational formula using adjacent pairs}\label{sec:variational}

There is a second way to test \eqref{eq:F}. A candidate lower bound can be evaluated from single shells and neighboring pairs of shells of two replicas. The bit in this calculation is fair and may be randomized. It plays a different role from the deterministic signs read on individual shells.

Let $X_0,\ldots,X_s$ now be any finite-state Markov chain of finite length, with expectation $E$ under its given law. Let $Q_i=Q_i(X_i)$ be centered real functions with
\[
 Q=\sum_{i=0}^s Q_i,\qquad |Q|\le1\quad\text{almost surely}.
\]
For each $0\le i<s$ choose a law $\nu_i$ of $(B,X_i,X_{i+1})$ in which $B$ is a fair sign and the pair has its given marginal. At every shared state $X_i$ require $\nu_{i-1}$ and $\nu_i$ to agree on $(B,X_i)$. Call such a family admissible. When $s=0$, use just a coupling of a fair sign with $X_0$. No simultaneous extension of the couplings preserving the full path law is required.

Use the local laws to compute
\[
 h_i=E_{\nu}[B\mid X_i],\qquad
 H_i=E_{\nu_i}[B\mid X_i,X_{i+1}].
\]
In the first expression either incident law can be used. Evaluate these functions on the given chain, and put
\begin{gather}
 A=\sum_{i=0}^s E[h_i Q_i],\qquad
 D=E h_0^2+\sum_{i=0}^{s-1}E(H_i-h_i)^2,\label{eq:score}\\
 K=I_\nu(B;X_0)+\sum_{i=0}^{s-1}I_{\nu_i}(B;X_{i+1}\mid X_i).
 \label{eq:cost}
\end{gather}
The first term of $K$ uses the chosen marginal of $(B,X_0)$. All the information quantities use binary logarithms.

\newpage
\begin{theorem}[One-bit variational formula]\label{thm:variational}
Over admissible families one has
\begin{equation}\label{eq:max}
 E Q^2=\max_{K\le1}(2A-D)=\max_{\rm all}(2A-D).
\end{equation}
For every such family define $Z=h_0+\sum_{i=0}^{s-1}(H_i-h_i)$ on the given chain. Then
\begin{equation}\label{eq:remainder}
 E Q^2-(2A-D)=E(Q-Z)^2 .
\end{equation}
In particular a score within $\xi$ of the optimum gives $\|Q-Z\|_2\le\sqrt{\xi}$.
\end{theorem}

\begin{proof}
Let $\mathcal F_i=\sigma(X_0,\ldots,X_i)$ and $Z_i=h_0+\sum_{j<i}(H_j-h_j)$. The Markov property gives
\[
 E[H_i\mid\mathcal F_i]=E[H_i\mid X_i]=h_i.
\]
The last equality follows from the local coupling since the pair marginal is correct. Thus $Z_i$ is a martingale with orthogonal increments and $E Z^2=D$.

We claim $E[Z_i\mid X_i]=h_i$ for all $i$. This is true initially. For the induction, conditioning $Z_i$ also on $X_{i+1}$ leaves its conditional mean given $X_i$ unchanged by the Markov property. It follows that
\[
 E[Z_{i+1}\mid X_i,X_{i+1}]=h_i+H_i-h_i=H_i .
\]
Projecting onto $X_{i+1}$ gives $h_{i+1}$ by consistency. Since $E[Z\mid\mathcal F_i]=Z_i$, we obtain $E[Z\mid X_i]=h_i$. Additivity now yields
$E[QZ]=\sum_i E[Q_i h_i]=A$. Expanding the square proves \eqref{eq:remainder}.

For attainment, first sample the chain, then sample a sign according to
\begin{equation}\label{eq:attain}
 P(B=1\mid X_0,\ldots,X_s)=(1+Q)/2 .
\end{equation}
This law exists because $|Q|\le1$, and the sign is fair because $E Q=0$. Use its local marginals. By conditioning, $h_i=E[Q\mid X_i]$ and $H_i=E[Q\mid X_i,X_{i+1}]$. Hence $A=E Q^2$. Moreover $h_0$ is the orthogonal projection of $Q$ onto the functions of $X_0$, and $H_i-h_i$ is its projection onto
\[
 \{g(X_i,X_{i+1}): E[g\mid X_i]=0\}.
\]
Indeed $H_i-h_i$ belongs to this space and $Q-H_i+h_i$ is orthogonal to it. These spaces and the initial space are mutually orthogonal since each $g$ has mean zero given $\mathcal F_i$. Thus $D\le E Q^2$. Substitution in \eqref{eq:remainder} forces equality and $Z=Q$ almost surely.

It remains to check the information budget for \eqref{eq:attain}. Write $X_{0:i}=(X_0,\ldots,X_i)$ and $\mathsf H$ for entropy in bits. Under this joint law the chain marginal retains its Markov property, so
\begin{align*}
 I(B;X_{i+1}\mid X_{0:i})
 &=\mathsf H(X_{i+1}\mid X_i)-\mathsf H(X_{i+1}\mid B,X_{0:i})\\
 &\ge\mathsf H(X_{i+1}\mid X_i)-\mathsf H(X_{i+1}\mid B,X_i)\\
 &= I(B;X_{i+1}\mid X_i).
\end{align*}
The inequality uses the decrease of conditional entropy under additional conditioning. The chain rule therefore gives $K\le I(B;X_{0:s})\le\mathsf H(B)=1$. This proves both maxima, including $s=0$ with empty sums.
\end{proof}

Only the data in \eqref{eq:score} and \eqref{eq:cost} are needed to evaluate a proposed family. The proof of attainment uses the entire path. In particular the formula by itself supplies no procedure for finding good local couplings from small subsystems.

\section{Overlaps and random-cluster connections}

\subsection{Two replicas}

In the graph setting of Theorem~\ref{thm:shell}, choose any one center. Take two independent samples $\sigma,\tau$ and use the joint shell states
$X_i=(\sigma_{S_i},\tau_{S_i})$. Their transition probabilities factor into those of the two chains, so the joint chain is Markov. Set
\begin{equation}\label{eq:additive}
 Q_i=\frac{1}{N}\sum_{y\in S_i} f_y(\sigma_y)f_y(\tau_y).
\end{equation}
Centering and independence give $E Q_i=0$. The total has magnitude at most one, and
\[
 E Q^2=\frac{1}{N^2}\sum_{y,z\in V}
 E[f_y(\sigma_y)f_z(\sigma_z)]\,E[f_y(\tau_y)f_z(\tau_z)]=F .
\]
Thus \eqref{eq:max} holds for $F$ at any center. In the Edwards--Anderson model this means taking the two replicas independently given $J$ and applying \eqref{eq:max} to the site overlap at fixed $J$. For example, any admissible family gives the lower bound $F_J\ge2A-D$ in that sample.

\subsection{Three- and four-state Potts models}

Let $a\in\{3,4\}$. Consider the Potts weight on a finite connected graph with free boundary, or on a periodic graph without wired vertices,
\[
 P(\sigma)\ \propto\
 \prod_{e=\{y,z\}\in\mathcal E}\exp\big(K_e\ind_{\{\sigma_y=\sigma_z\}}\big),
 \qquad \sigma_y\in\{1,\ldots,a\}.
\]
Choose $f_y(\sigma_y)=\ind_{\{\sigma_y=1\}}-\ind_{\{\sigma_y=2\}}$. Color permutation symmetry implies centering. For $p_{yz}=P(\sigma_y=\sigma_z)$ each ordered equal pair of colors has probability $p_{yz}/a$, and each ordered distinct pair has probability $(1-p_{yz})/[a(a-1)]$. Hence
\begin{equation}\label{eq:potts}
 C_{yz}=\frac{2}{a}\,\frac{a p_{yz}-1}{a-1}.
\end{equation}

For $K_e\ge0$, expand each factor as $1+(e^{K_e}-1)\ind_{\{\sigma_y=\sigma_z\}}$. In the Edwards--Sokal representation \cite{ES}, selecting the second term on the edges of $\omega\subseteq\mathcal E$ restricts the coloring to be constant on each component of $(V,\omega)$. Summing over the colors gives the random-cluster law
\[
 \phi(\omega)\ \propto\ a^{k(\omega)}\prod_{e\in\omega}(e^{K_e}-1)
\]
where $k(\omega)$ includes isolated vertices. Given $\omega$ the component colors are independent and uniform. Therefore $p_{yz}=\phi(y\leftrightarrow z)+(1-\phi(y\leftrightarrow z))/a$, and \eqref{eq:potts} gives
\begin{equation}\label{eq:fk}
 F=\frac{4}{a^2N^2}\sum_{y,z\in V}\phi(y\leftrightarrow z)^2.
\end{equation}
The square is the probability of connection in both of two independent edge configurations. Theorem~\ref{thm:shell} tests this average through one spin sample, with the factor in \eqref{eq:fk}. Theorem~\ref{thm:variational} uses \eqref{eq:additive} on two samples. In both cases the shell states are full spin configurations. No Markov property of an observed color difference alone is needed.

\subsection{Averaging the samplewise criterion}

For either model with random couplings, consider any sequence of graphs and compute $F_J$ before averaging over $J$. If $\E F_J\ge b>0$, then $0\le F_J\le1$ gives
\[
 \Prob(F_J\ge b/2)\ge \frac{b}{2-b}.
\]
Theorem~\ref{thm:shell} applies on this event with $\delta=b/2$. Conversely if on a disorder event of probability at least $\alpha>0$ there are signs with agreement probability at least $1-\epsilon$, mass at least $\rho_*>0$ and visibility at least $v_*>4\epsilon$, then
\[
 \E F_J\ge \alpha\rho_*^2(\sqrt{v_*}-2\sqrt\epsilon)^4 .
\]
Taking constants independent of size gives the equivalence for a positive lower limit. Here the center and interval can vary with the sample. Theorem~\ref{thm:fixed} removes that freedom on Ising cubes. These tests leave the size of the overlap or connectivity in a given temperature regime to be estimated.

\end{document}